\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,top=1in,bottom=1.05in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A counterexample to single-letter optimality in the two-decoder Heegard--Berger problem},
 pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Information theory and source coding}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\HB}{R_{\mathrm{HB}}}
\newcommand{\op}{R_{\mathrm{op}}}
\newcommand{\U}{\mathcal U}
\newcommand{\J}{\mathcal J}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\given}{\mid}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}\,#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-2.2em}A counterexample to single-letter optimality\\
in the two-decoder Heegard--Berger problem}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
For an explicit finite memoryless source with full joint support, the
two-decoder Heegard--Berger single-letter rate exceeds the operational
rate by more than $1991/24576$ bits per sample at equal distortions
$2^{-15}$. Each decoder incurs Hamming loss on a different function of
the source. The encoder broadcasts a permutation index that pairs
positions where each decoder knows the answer it needs at the other
position. To bound every single-letter scheme, we compare a posterior
entropy expression with the logarithm of the largest operator norm
among a family of prediction matrices. The comparison is uniform
over all finite auxiliary laws.
With deterministic side information and growing finite alphabets, the
additive gap at vanishing expected loss is unbounded.
\end{abstract}

\section{The two-decoder question}

How much can a single broadcast save when the two recipients know
different things about the source? In the scheme of Heegard and
Berger~\cite{HB}, each decoder uses its side information to recover a
common description and then a refinement intended for that decoder.
For two decoders the resulting single-letter expression is achievable.
It is exact for degraded side information. When the first decoder
must recover a function $\widetilde X$ of the source at vanishing loss,
Timo, Oechtering and Wigger~\cite[Theorem~6]{TOW} proved optimality
if $Y_2$ is less noisy than $Y_1$ conditional on $\widetilde X$ and
$H(\widetilde X\given Y_1)\ge H(\widetilde X\given Y_2)$. Whether
the expression is optimal for arbitrary finite joint laws remained open.

Timo, Chan and Grant~\cite{TCG} gave a counterexample to the
multi-decoder upper bound of \cite[Theorem~2]{HB} for three or more
decoders. In their three-decoder example the proposed rate is zero
although a positive rate is necessary. As \cite[Remark~1(iv)]{TOW}
explains, the two-decoder achievability statement is unaffected.
We disprove its universal optimality by showing that a fixed-length
block code can use strictly less rate than every point of the closed
single-letter region at the same distortion budgets.

\subsection{Operational and single-letter regions}

All alphabets are finite and logarithms are to base two. The triples
$(X_s,Y_{1s},Y_{2s})$ are independent copies of $(X,Y_1,Y_2)$. At block
length $n\ge1$ the encoder observes only $X^n$ and sends one fixed-length
message of $b$ bits. Decoder $h\in\{1,2\}$ uses the message and $Y_h^n$
to produce $\widehat A_h^n$. For bounded nonnegative losses $d_h$ the
rate and distortions are
\[
 r_n=b/n,\qquad
 D_{h,n}=n^{-1}\sum_{s=1}^n \E\,d_h(X_s,\widehat A_{hs}).
\]
The operational region consists of triples $(R,D_1,D_2)$ bounding the
respective limit superiors along a sequence of codes with $n\to\infty$.
Write $\op(D_1,D_2)$ for its infimum rate. In particular, zero
distortion means vanishing expected average loss.

For the single-letter region take arbitrary finite auxiliaries satisfying
\[
 (W,R_1,R_2)\;-\;X\;-\;(Y_1,Y_2)
\]
and reconstructions $\widehat A_h=\phi_h(W,R_h,Y_h)$. Here $R_h$ denotes
a refinement random variable. Put
\[
 C_h=I(X;W\given Y_h),\qquad P_h=I(X;R_h\given W,Y_h).
\]
We take the closure of the union of all triples satisfying
\begin{equation}\label{eq:region}
 R\ge \max\{C_1,C_2\}+P_1+P_2,\qquad
 D_h\ge \E\,d_h(X,\widehat A_h)\quad(h=1,2).
\end{equation}
Its infimum rate is $\HB(D_1,D_2)$. This is the two-decoder bound
of \cite{HB}, in the form of \cite[Lemma~2]{TOW}. We need no
cardinality bounds on the finite auxiliaries. The refinements
may be coupled given $(W,X)$. Time sharing is included by adjoining an
independent selector to $W$, since the maximum of the averaged common
costs is at most the average of the maxima.

\begin{theorem}\label{thm:main}
There is a finite source with full support on
$\mathcal X\times\mathcal Y_1\times\mathcal Y_2$ and losses
$d_h(x,a)=\ind\{A_h(x)\ne a\}$ for which, at $D=2^{-15}$,
\begin{equation}\label{eq:rates}
 \op(D,D)\le \frac{96257}{4096},
 \qquad
 \HB(D,D)>\frac{579533}{24576}.
\end{equation}
In particular $\HB(D,D)-\op(D,D)>1991/24576$ bits per sample.
A deterministic fixed-length code of length $2^{79}$ suffices for the
operational bound.

With deterministic side information the same bounds hold, and
\[
 \op(0,0)\le \tfrac{47}{2},\qquad
 \HB(0,0)\ge 23+\log(3/2).
\]
Furthermore, for each integer $q\ge2$ there is a finite source with
deterministic side information and the same form of losses such that
\[
 \HB(0,0)-\op(0,0)\ge \tfrac12\log q-1.
\]
\end{theorem}

The rational bounds in Theorem~\ref{thm:main} are the ones verified
in Lean~4. Section~\ref{sec:sharper} gives a further analytic estimate
of more than $1/9$ bit per sample for the same two finite examples.

\subsection{Where the gain occurs}

Suppose a decoder knows $u$ and needs $i$ at one position, and knows
$i$ and needs $u$ at another. Once told that the positions form a pair,
it can fill both requests. We arrange for the \emph{same} pairing to
serve the second decoder. The cost of specifying many pairs depends on
the size of the set of admissible records. A single equality cuts this
size by a factor of $q$. The challenge is to prevent the one-letter scheme
from exploiting that equality just as efficiently.

For independent source components degraded in opposite orders,
Watanabe~\cite{Wat} showed how
joint coding can improve on separate coding. In that setting a single
maximum over the two total common costs already captures the gain.
Our lower bound applies even with this maximum replaced by the
arithmetic mean.

The deterministic problem at vanishing loss
can be viewed as two-user computation broadcast. Sun and Jafar~\cite{SJ}
showed that an entropy converse can be loose for nonlinear demands.
The independent-set description in \cite[Corollary~1]{MKS} gives
another comparison. Two source letters conflict if some decoder sees the
same side symbol and needs different answers. A random independent
set containing the source letter can serve as $W$ with both refinements
constant.
Here we need a lower bound on the cost of an \emph{achievable scheme}
optimized over all its auxiliary laws. We obtain it by conditioning on
the common description and testing which pairs of local predictions
are compatible with the equality. For uniform independent questions,
the scalar relaxation $\mathrm{val}^{++}$ in Ambainis's study of repeated
CHSH games~\cite[Section~3.1]{Amb} takes the form $\rho/\sqrt S$ for our
predicate, with $S$ and $\rho$ defined below.

The proof proceeds directly from a block code and a uniform inequality
for \eqref{eq:region}. It leaves open the exact operational
rate--distortion region in general and the exact rates for our examples.
The separate binary problem with a binary symmetric channel (BSC) at
one decoder, a binary erasure channel (BEC) at the other and Hamming
losses on the source also remains open in general. For certain binary
parameters Mergen~\cite{Mer} gives exact diagonal regimes and separates
the single-letter rate from a cut-set lower bound. Such a comparison
alone leaves room for equality between the operational and single-letter
rates.

\section{Records with complementary demands}\label{sec:records}

Let $\U$ and $\J$ be disjoint sets of sizes $B$ and $k$. Write $S=Bk$.
A map $L:\U\times\J\to[q]$, where $[q]=\{1,\ldots,q\}$, is
\emph{balanced} if, for every $j$, each label occurs $B/q$ times as
$u$ varies. For $q=2$ we use labels $0,1$. Let $Z=(U,J,I,V)$ be
uniform on the record set
\begin{equation}\label{eq:records}
 E=\{(u,j,i,v)\in\U\times\J\times\J\times\U:
               L(u,j)=L(v,i)\},\qquad m=|E|=S^2/q.
\end{equation}
Indeed, one may draw $U,J,I$ independently and uniformly and then draw
$V$ uniformly from the $B/q$ solutions. Exchanging $(U,J)$ with
$(V,I)$ preserves the uniform law. In particular both pairs are uniform
on $\U\times\J$.

Let $T$ be an independent fair bit and set $X=(T,Z)$. Decoder $h$ sees
$Y_h=(T,Q_h)$ and wants $A_h$. Its reproduction alphabet is
$\U\sqcup\J$, of size $d=B+k$, with Hamming loss on $A_h$. Both rates
are finite even at zero distortion, by sending $X$ or taking $W=X$.
The tag $T$ specifies the following assignment.
\begin{center}
\begin{tabular}{c@{\qquad}cc@{\qquad}cc}
\toprule
 &\multicolumn{2}{c}{Decoder 1}&\multicolumn{2}{c}{Decoder 2}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$T$ & observes $Q_1$ & wants $A_1$ & observes $Q_2$ & wants $A_2$\\
\midrule
0 & $U$ & $I$ & $J$ & $V$\\
1 & $I$ & $U$ & $V$ & $J$\\
\bottomrule
\end{tabular}
\end{center}
For example, when two positions have opposite tags and identical $Z$,
decoder 2 reads $V$ at the second position to answer the first and
$J$ at the first to answer the second. Each decoder observes one
uniform element of $\U$ half the time and one uniform element of $\J$
otherwise. Since the side information is a function of $X$,
\begin{equation}\label{eq:prior}
 H(X\given Y_h)=H(Z\given T)-H(Q_h\given T)
             =\log m-\tfrac12\log S,\qquad h=1,2.
\end{equation}

\section{Communicating the pairing}\label{sec:code}

Conditional on the tag sequence, the two lists of records are independent.
Their multiplicities generally differ.
We first cover pairs of words with identical multiplicities, then charge
the discrepancies to distortion.

\begin{samepage}
\begin{lemma}\label{lem:cover}
For every $\ell\ge0$ one can fix a list of at most
\[
 M_\ell=\left\lceil m^\ell(2\ell\log m+1)\right\rceil
\]
permutations of $[\ell]$ such that any two words $z,z'$ in $E^\ell$
of the same type satisfy $z_s=z'_{\pi(s)}$ for all $s$ for some listed
permutation $\pi$.
\end{lemma}
\end{samepage}
\begin{proof}
A uniformly random permutation of a word is uniform on its type
class, which has size at most $m^\ell$. For $M_\ell$ independent
permutations the probability of missing any required ordered pair is
at most
\[
 m^{2\ell}\exp(-M_\ell/m^\ell)
 \le \exp\bigl(2\ell(\ln m-\log m)-1\bigr)<1.
\]
For $\ell=0$ take the empty permutation.
\end{proof}

\begin{proposition}\label{prop:code}
For every $n$ there is a deterministic code with
\begin{equation}\label{eq:code}
 b=\left\lceil\log\max_{0\le\ell\le\lfloor n/2\rfloor}M_\ell\right\rceil,
 \qquad D_{h,n}\le\sqrt{\frac{m-1}{n}}+\frac1{\sqrt n}.
\end{equation}
Consequently $\op(0,0)\le\tfrac12\log m=\log S-\tfrac12\log q$.
\end{proposition}
\begin{proof}
Fix the lists of Lemma~\ref{lem:cover} in advance, for example by
taking the lexicographically first covering list of each prescribed
size with repetitions allowed. Fix orders for all choices below.
If $n_0,n_1$ count the tags, take the first $\ell=\min(n_0,n_1)$
positions of each tag in chronological order. Write $z,z'$ for the
respective words and $N_a,N'_a$ for their counts of record $a$.

Replace excess letters in $z'$ by deficient ones until the type agrees
with that of $z$. This changes exactly
\[
 r=\tfrac12\sum_{a\in E}|N_a-N'_a|
\]
positions. Select a permutation from the list matching $z$ to the
edited word. The encoder sends only its index, padded to $b$ bits.
Each decoder knows both ordered position lists and $\ell$ from its own
tags. In every pair it copies its own side symbol $Q_h$ from each
position to the other as the reconstruction there. At unused positions
it outputs a fixed reproduction. The decoders have no need to identify
the edits. At most $r$ pairs disagree in the original words, so the
number of errors at each decoder is at most $2r+|n_0-n_1|$.

Given $T^n$, the original words are independent and uniform on
$E^\ell$. Each count difference has mean zero and variance
$2\ell m^{-1}(1-m^{-1})$. Thus
\[
 \E[2r\given T^n]\le
 \sum_{a\in E}\sqrt{\E[(N_a-N'_a)^2\given T^n]}
 =\sqrt{2\ell(m-1)}.
\]
Also $\E|n_0-n_1|\le\sqrt n$ by the second moment of a sum of $n$
independent fair signs. This proves \eqref{eq:code}. For fixed $m$,
$b\le (n/2)\log m+O(\log n)$, giving the asserted limit.
\end{proof}

\section{A uniform lower bound for one letter}\label{sec:lower}

For tag zero, two local prediction rules $f:\U\to\J$ and $g:\J\to\U$
would fill in $I=f(U)$ and $V=g(J)$. A proposed pair of answers can
occur only if the resulting record belongs to $E$. Define
\begin{equation}\label{eq:matrix}
 M(f,g)_{uj}=\ind\{L(u,j)=L(g(j),f(u))\},\qquad
 \rho=\max_{f,g}\|M(f,g)\|_{2\to2},
\end{equation}
where the norm is the Euclidean operator norm. For tag one the
observations are $i,v$ and the predictions are $g(i),f(v)$. The
entry at $(i,v)$ is then $M(f,g)_{vi}$. Thus both tags give the same
maximum norm.

After observing a common description, a decoder may face a very
nonuniform distribution of questions. Counting the ones in a matrix
would treat all questions equally. The operator norm allows each
decoder's questions to be weighted by the square roots of their
posterior probabilities.

\begin{lemma}[Posterior inequality]\label{lem:post}
Fix a tag and any law $p$ on $E$. With entropies evaluated under $p$,
\begin{equation}\label{eq:post}
 H(Z)-\tfrac12\bigl(H(Q_1)+H(Q_2)\bigr)
       -H(A_1\given Q_1)-H(A_2\given Q_2)\le\log\rho.
\end{equation}
\end{lemma}
\begin{proof}
Evaluate $q_h,a_h$ at a record $z$, and put
\[
 b_z=\sqrt{p_{Q_1}(q_1)p_{Q_2}(q_2)}\,
 p_{A_1\mid Q_1}(a_1\mid q_1)\,p_{A_2\mid Q_2}(a_2\mid q_2).
\]
At null questions use any distribution on answers of the appropriate
type. For $p_z>0$ we have $b_z>0$. Writing $F(p)$ for the left side of
\eqref{eq:post}, expansion followed by Jensen's inequality gives
\[
 F(p)=\sum_{z:p_z>0}p_z\log(b_z/p_z)
 \le\log\sum_{z:p_z>0} b_z\le\log\sum_{z\in E} b_z .
\]

To evaluate the sum, draw a prediction for every question of each
decoder according to its conditional answer law, independently across
questions and decoders. At fixed questions the chance of a prescribed
pair of answers is exactly the product of the two conditional
probabilities above. The questions and answers together specify a
unique record. Hence, with $x_{q_1}=\sqrt{p_{Q_1}(q_1)}$ and
$y_{q_2}=\sqrt{p_{Q_2}(q_2)}$,
\[
 \sum_{z\in E} b_z=\E[x^\top M_t y]\le \rho,
\]
where $M_t$ is the sampled matrix in \eqref{eq:matrix} or its transpose
and $x,y$ are unit vectors. Independence enters only in sampling these
tables. The law $p$ may couple the answers arbitrarily.
\end{proof}

\begin{proposition}\label{prop:lower}
For every real $K\ge0$, set $c_K=\log(1+(d-1)2^{-K})$. Every point
of the closed region \eqref{eq:region} for the source of
Section~\ref{sec:records} satisfies
\begin{equation}\label{eq:half}
 R+K(D_1+D_2)\ge \log m-\tfrac12\log S-\log\rho-2c_K .
\end{equation}
\end{proposition}
\begin{proof}
Write $e_h=\Pr\{\widehat A_h\ne A_h\}$. Given $(W,R_h,Y_h)$, compare
the law of $A_h$ with the probability distribution on the entire
reproduction alphabet given by
\[
 a\longmapsto \frac{2^{-K\ind\{a\ne\widehat A_h\}}}{1+(d-1)2^{-K}} .
\]
Nonnegativity of relative entropy, followed by averaging, gives
$H(A_h\given W,R_h,Y_h)\le K e_h+c_K$. As $A_h$ is a function of $X$,
\begin{equation}\label{eq:private}
 P_h\ge I(A_h;R_h\given W,Y_h)
     \ge H(A_h\given W,Y_h)-K e_h-c_K .
\end{equation}

Apply Lemma~\ref{lem:post} to each posterior given $(W,T)=(w,t)$ of
positive probability and average. The result is $\Delta\le\log\rho$,
where
\[
 \Delta=H(Z\given W,T)-\tfrac12\sum_{h=1}^2 H(Q_h\given W,T)
            -\sum_{h=1}^2 H(A_h\given W,T,Q_h).
\]
Since $Q_h$ is determined by $(Z,T)$,
\[
 H(X\given W,Y_h)=H(Z\given W,T)-H(Q_h\given W,T).
\]
Using \eqref{eq:prior} and \eqref{eq:private} now yields
\begin{align*}
 \max_h C_h+P_1+P_2+K(e_1+e_2)
 &\ge \tfrac12(C_1+C_2)+\sum_{h=1}^2 H(A_h\given W,Y_h)-2c_K\\
 &=\log m-\tfrac12\log S-\Delta-2c_K .
\end{align*}
We used the same weights $(1/2,1/2)$ for both tags. In particular
we never moved the maximum inside an average over tags. For fixed $K$ the half-space
\eqref{eq:half} is closed, convex and upward closed. It therefore
contains the entire region, including its limit points.
\end{proof}

At zero distortion we may now send $K$ to infinity. Subtracting the
rate upper bound in Proposition~\ref{prop:code} gives
\begin{equation}\label{eq:target}
 \HB(0,0)-\op(0,0)
 \ge \tfrac12\log(m/S)-\log\rho
 =\log\frac{\sqrt{S/q}}{\rho}.
\end{equation}
This explains the target for the lookup function. We need every
one-letter prediction matrix to have norm smaller than $\sqrt{S/q}$.

\section{A finite witness}\label{sec:witness}

\subsection{A binary lookup with small prediction norms}

We choose $k=256$, $B=2^{16}$ and $q=2$. To control an arbitrary rule
$f(u)$ we will bound a maximum over $k$ candidate answers. A fourth
moment suffices, so we can generate the $256$ signs needed in each row
from just sixteen bits.

Identify $\J$ with $F=\F_{256}$ and $\U$ with $\F_2^{16}$. Use the
polynomial basis of $F$ modulo $t^8+t^4+t^3+t^2+1$. For concreteness,
encoding coefficients as bits with the constant term least significant,
the remainders on division by the monic polynomials with constant
term one, in increasing integer order within degrees $1$ through $4$,
are respectively
\[
 (1),\quad (2,2),\quad (2,2,5,2),\quad (13,11,12,8,10,2,2,10).
\]
This verifies irreducibility, since any proper factorization has a
factor of degree at most four. Concatenate two field elements in binary
coordinates, with the first in the high byte, and set
\begin{equation}\label{eq:mask}
 h_j=(j,j^3+1),\qquad L(u,j)=\langle u,h_j\rangle_{\F_2}.
\end{equation}
Here the inner product is the ordinary binary dot product. Each mask
is nonzero, so the lookup is balanced.

\begin{lemma}\label{lem:norm}
For \eqref{eq:mask} one has
\[
 \rho\le \frac{\sqrt S}{2}\left(1+(3/k)^{1/4}\right)
     < \frac{2\sqrt S}{3}.
\]
\end{lemma}
\begin{proof}
The masks are distinct, and the sum of two distinct masks identifies
the unordered pair. Indeed it gives $s=j+j'\ne0$ and
$j^3+j'^3=s^3+sjj'$, hence $jj'$. The indices are the two roots of
$x^2+sx+jj'$. Thus four distinct masks cannot sum to zero.

For uniform $u$ let $\epsilon_j(u)=(-1)^{L(u,j)}$. A product of signs
has mean zero unless the corresponding masks sum to zero, by flipping
a bit in a nonzero coordinate of the sum. In a product of four signs
the only surviving terms therefore have even multiplicities. For any
real unit vector $a$ this gives
\begin{equation}\label{eq:moment}
 \E_u\left(\sum_j a_j\epsilon_j(u)\right)^4
   =\sum_j a_j^4+6\sum_{j<j'}a_j^2a_{j'}^2
   =3-2\sum_j a_j^4\le3 .
\end{equation}

Fix $f,g$ and a nonnegative unit vector $y$ indexed by $\J$. Since
$M=M(f,g)$ is nonnegative, $|My|\le M|y|$ entrywise for arbitrary
real inputs, so the restriction to nonnegative inputs costs nothing.
For each $i$ put
\[
 Z_i(u)=\sum_j y_j(-1)^{L(g(j),i)}\epsilon_j(u).
\]
Its coefficients form a unit vector. The choice $i=f(u)$ may depend
on every bit of $u$, but \eqref{eq:moment} gives
\begin{equation}\label{eq:max}
 \left(\E_u\max_i |Z_i(u)|^2\right)^{1/2}
 \le\left(\sum_i\E_u|Z_i(u)|^4\right)^{1/4}\le(3k)^{1/4}.
\end{equation}
The equality indicator is $(1+\epsilon_j(u)(-1)^{L(g(j),f(u))})/2$.
Hence
\[
 (My)_u=\tfrac12\left(\sum_j y_j+Z_{f(u)}(u)\right).
\]
The Euclidean norm over the rows is $\sqrt B$ times the probability
$L^2$ norm under uniform $u$. The triangle inequality and
$\sum_j y_j\le\sqrt k$ give
$\|My\|_2\le\tfrac12\sqrt B(\sqrt k+(3k)^{1/4})$.
Finally $(3/k)^{1/4}<1/3$ since $243<256$.
\end{proof}

\subsection{A positive distortion budget}\label{sec:budget}

For this lookup $S=2^{24}$, $m=2^{47}$, and $X$ has $2^{48}$
equiprobable values. Proposition~\ref{prop:code} gives
$\op(0,0)\le47/2$. By Proposition~\ref{prop:lower} and
Lemma~\ref{lem:norm}, for every finite $K\ge0$,
\begin{equation}\label{eq:penalty}
 \HB(D_1,D_2)\ge 35-\log\rho-2c_K-K(D_1+D_2)
 >23+\log(3/2)-2c_K-K(D_1+D_2).
\end{equation}
Setting $D_1=D_2=0$ and letting $K\to\infty$ gives
$\HB(0,0)\ge23+\log(3/2)$.

Take $K=32$. As $d=65792<2^{17}$ and $\log(1+x)\le2x$ for $x\ge0$,
we have $2c_{32}\le4(d-1)2^{-32}<2^{-13}$. Also
$(3/2)^{12}>2^7$. For $D=2^{-15}$ it follows that
\begin{equation}\label{eq:rational}
 \HB(D,D)>23+\frac7{12}-2^{-13}-2^{-9}
             =\frac{579533}{24576}.
\end{equation}
The strict slack in \eqref{eq:penalty} is uniform because $\rho$
depends only on the lookup.

For $n=2^{79}$ the list sizes are
$M_\ell=2^{47\ell}(94\ell+1)$. Since $\ell\le2^{78}$ and
$94\cdot2^{78}+1\le2^{85}$, Proposition~\ref{prop:code} gives
\begin{equation}\label{eq:finite}
 \frac bn\le\frac{47}{2}+\frac{85}{2^{79}}
 <\frac{47}{2}+2^{-12}=\frac{96257}{4096},\qquad
 D_{h,n}<2^{-16}+2^{-39}.
\end{equation}
In particular there is room to perturb the side information.

\subsection{Full support}\label{sec:noisy}

Keep $\mathcal X=\{0,1\}\times E$. Take the side alphabets to be the
ranges of the two original functions $Y_h(X)$, namely
\[
 \mathcal Y_1=(\{0\}\times\U)\cup(\{1\}\times\J),\qquad
 \mathcal Y_2=(\{0\}\times\J)\cup(\{1\}\times\U).
\]
Independently for each decoder and each sample, replace the entire
side symbol, including its tag, with probability $\eta=2^{-100}$ by
an independent uniform draw from $\mathcal Y_h$. Write $\widetilde Y_h$
for the result. The encoder observes no replacement information.
Every triple in the product alphabet has probability at least
$\eta^2/(2md^2)>0$.

Any auxiliary kernel given $X$ for the noisy model can be used in
the original model. Under this coupling,
\begin{align*}
 I(X;W\given Y_h)&\le I(X;W\given\widetilde Y_h),\\
 I(X;R_h\given W,Y_h)&\le I(X;R_h\given W,\widetilde Y_h).
\end{align*}
Indeed, degrading the side symbol increases or preserves the first
entropy in each difference, while the subtracted terms $H(W\given X)$
and $H(R_h\given W,X)$ are unchanged. With the original side symbol
the decoder could simulate the degradation and apply the noisy rule.
Minimizing conditional expected loss at each observation gives a
deterministic rule at least as good. Thus the noisy single-letter
region is contained in the original one, also after closure.
The bound \eqref{eq:rational} carries over.

Use the same encoder and apply the copy rule to the observed tags,
with a fixed output if the index is invalid for the resulting list.
Decoder $h$ agrees with its original output whenever its own block
has no replacements. Even charging loss one on the entire block
otherwise, its expected average distortion is less than
\[
 2^{-16}+2^{-39}+n\eta=2^{-16}+2^{-39}+2^{-21}<2^{-15}.
\]
Repeating the fixed code on independent blocks preserves its rate and
expected distortions. A final incomplete block can be left uncoded at
vanishing cost in average loss. This proves \eqref{eq:rates} in both
models. Subtraction gives the claimed strict gap since
$579533-6\cdot96257=1991$.

\section{An unbounded gap at vanishing loss}\label{sec:family}

The binary lookup used a short seed. To increase the
gap we instead let the seed contain an independent label at every
index. Fix an integer $q\ge2$, take $k\ge3q^4$ and set
\[
 \J=[k],\qquad \U=[q]^k,\qquad B=q^k,\qquad L(u,j)=u_j .
\]
This lookup is balanced. Use the original deterministic sides of
Section~\ref{sec:records}.

Fix $g$, a nonnegative unit vector $y$ and an index $i$. For uniform
$u$ the random variables $\xi_j=\ind\{u_j=g(j)_i\}-1/q$ are
independent, centered and bounded by one in absolute value. Thus
$Z_i(u)=\sum_j y_j\xi_j$ satisfies
\[
 \E_u Z_i^4
 =\sum_j y_j^4\E_u\xi_j^4
   +6\sum_{j<j'}y_j^2y_{j'}^2\,\E_u\xi_j^2\,\E_u\xi_{j'}^2
 \le 3.
\]
Indeed every other term has a singleton index and vanishes.
Now $(M(f,g)y)_u=q^{-1}\sum_j y_j+Z_{f(u)}(u)$. Applying
\eqref{eq:max} and converting to Euclidean norm as before gives
\[
 \rho\le \sqrt S\left(\frac1q+(3/k)^{1/4}\right)
       \le\frac{2\sqrt S}{q}.
\]
Consequently Proposition~\ref{prop:lower} at vanishing loss and
Proposition~\ref{prop:code} give, respectively,
\[
 \HB(0,0)\ge\log S-1,\qquad
 \op(0,0)\le\log S-\tfrac12\log q .
\]
Their difference is at least $\tfrac12\log q-1$, as also follows
from \eqref{eq:target}. We take the block length to infinity for
each fixed finite alphabet before increasing $q$. This completes
the proof of Theorem~\ref{thm:main}.

\section{What the prediction norm measures}\label{sec:discussion}

The bound in Lemma~\ref{lem:post} is sharp over individual posteriors.
Fix a maximizing matrix $M_t$ for the given tag and nonnegative unit
singular vectors $x,y$ with $M_t y=\rho x$ and $M_t^\top x=\rho y$.
Such vectors exist by maximizing the bilinear form and taking absolute
values. Give each compatible question pair $(a,b)$ mass $x_a y_b/\rho$
on the record selected by the two tables. The marginals are $x_a^2$
and $y_b^2$, so the masses sum to one. The answers are deterministic
given their own questions, and $b_z/p_z=\rho$ on the support in the
proof of Lemma~\ref{lem:post}. This gives equality. Attainment of the
rate bound would require posteriors that also average to the prescribed
prior.

One can see the effect of pairing directly in the prediction
matrices. Consider two positions with tags zero and one. For a row
$(u,i)$, decoder 1 predicts $(i,u)$. For a column $(j,v)$, decoder 2
predicts $(v,j)$. The two positions impose exactly the same test,
$L(u,j)=L(v,i)$. The joint matrix has size $S\times S$ with $m$ ones.
Testing it against the two constant unit vectors gives norm at least
$m/S$. In the binary construction this is $S/2$, whereas the product
of the separate maximum norms is $\rho^2<4S/9$. The ratio exceeds
$9/8$. The permutation code turns this local observation into a coding
gain for independent samples by choosing the pairs after seeing the
block.

For perspective, the exact zero-distortion rates of the deterministic
binary-lookup example lie in the intervals
\[
 23\le\op(0,0)\le 23.5,\qquad
 23+\log(3/2)\le\HB(0,0)\le24 .
\]
For the operational lower bound, a receiver with both sides and the message
$M$ can run both decoders. Given both sides, the two true demands
determine $X$. By the chain rule and the same conditional entropy
estimate used in \eqref{eq:private},
\[
 H(X^n\given M,Y_1^n,Y_2^n)
 \le n\bigl(K(D_{1,n}+D_{2,n})+2c_K\bigr).
\]
Since $I(X^n;M\given Y_1^n,Y_2^n)\le b$, taking $n\to\infty$ at
vanishing loss and then $K\to\infty$ gives
$\op(0,0)\ge H(X\given Y_1,Y_2)=\log m-\log S=23$.
For the single-letter upper bound take $W$ constant and
$R_h=A_h$. Both $(U,I)$ and $(V,J)$ are uniform on $\U\times\J$
by the sampling description and symmetry. Thus
$H(A_1\given Y_1)+H(A_2\given Y_2)=\log S=24$.

\newpage
\subsection{A sharper estimate from the same fourth moments}\label{sec:sharper}

In both constructions the diagonal terms of $Z_i^2$ have a simple
bound. Keeping them out of the maximum estimate improves the constants.
Write $Z_i=\sum_j y_j\xi_{ij}$, where $\xi_{ij}$ is
$(-1)^{L(g(j),i)}\epsilon_j(u)$ in Section~\ref{sec:witness} or the centered indicator of
Section~\ref{sec:family}. Put $v=\E\xi_{ij}^2$, respectively $1$ or
$(q-1)/q^2$. For a unit vector $y$,
\[
 Z_i^2=\sum_j y_j^2\xi_{ij}^2+C_i,\qquad
 C_i=2\sum_{j<l} y_j y_l\xi_{ij}\xi_{il}.
\]
The first sum is at most one. Distinct unordered pairs in $C_i$ are
orthogonal by the mask calculation or by independence and centering.
Thus $\E C_i^2=4v^2\sum_{j<l}y_j^2y_l^2\le 2v^2$, and
\[
 \E\max_i Z_i^2\le 1+\E\sqrt{\sum_i C_i^2}\le 1+v\sqrt{2k}.
\]
For the binary lookup, the triangle inequality of Lemma~\ref{lem:norm}
now gives
\[
 \frac{\rho}{\sqrt S}\le
 \frac12\left(1+\frac{\sqrt{1+\sqrt{512}}}{16}\right)
 <\frac{167}{256},
\]
since $1+\sqrt{512}<(39/8)^2$. As $167^{13}<2^{96}$, we have
$\log(256/167)>8/13$. Substituting in \eqref{eq:penalty} and using
the same code and degradation argument at $D=2^{-15}$ improves the
gap in both models to
\[
 \HB(D,D)-\op(D,D)>
 \frac8{13}-\frac12-2^{-13}-2^{-9}-2^{-12}>\frac19.
\]

For the coordinate lookup of Section~\ref{sec:family}, $v\le 1/q$ gives
\[
 \frac{\rho}{\sqrt S}\le\frac1q+
 \sqrt{\frac1k+\frac{\sqrt2}{q\sqrt k}}.
\]
Hence $k\ge 4q^2$ suffices for $\rho\le 2\sqrt S/q$, since
$1/4+1/\sqrt2<1$. If $k/q^2\to\infty$, substituting in
\eqref{eq:target} reduces the one-bit loss in Section~\ref{sec:family} to
$\log(1+\sqrt{q^2/k+\sqrt2\,q/\sqrt k})=o(1)$.

The quadratic order is necessary for this norm target for $q>4$.
Fix a column $j$ and choose $g(j)$ containing $\min(k,q)$ distinct
labels. Whenever $u_j$ occurs in $g(j)$, choose $f(u)$ to point to
one such occurrence. Testing on the $j$th coordinate vector gives
$\rho^2\ge B\min(k,q)/q$. Thus $\rho^2\le4Bk/q^2$ rules out $k<q$
and forces $k\ge q^2/4$.

For a general lookup the centered indicator is
$\ind\{L(u,j)=L(g(j),i)\}-1/q$. The upper bound uses only uniformity
and four-wise independence of the labels in a uniformly chosen row.
For $q=2^s$ with $s\ge1$, take $k=4q^2$ and identify the columns
with $\F_k$. Fix a surjective binary linear map
$\pi:\F_k\to\F_2^s$. Draw a row $u=(a_0,a_1,a_2,a_3)$ uniformly
from $\F_2^s\times\F_k^3$ and use the label
\[
 L(u,j)=a_0+\pi(a_1j+a_2j^2+a_3j^3).
\]
Equivalently, project a uniform polynomial of degree at most three
over $\F_k$, since its projected constant term is uniform on $\F_2^s$.
Evaluation at four distinct points is invertible on
the four coefficients by the Vandermonde determinant. The projected
labels are therefore four-wise independent and uniform. This gives
the same $\tfrac12\log q-1$ gap with $B=qk^3$ and
$2B^2k^2/q=2^{17}q^{17}$ source letters.

\section*{Verification}
The companion program checks the field arithmetic, mask pair sums,
a signed fourth moment and the rational comparisons. It tests the
projected polynomial at $q=2$, compares posterior formulas numerically
and exhausts the length-four blocks of a toy source. The uniform
bounds and covering argument are analytic. The program does not
construct the length-$2^{79}$ codebook.

\paragraph{Formalization.}
The companion Lean~4 archive proves all six numbered results without
custom axioms. It includes the full-support gap $>1991/24576$ at
$D=2^{-15}$ with block length $2^{79}$, the deterministic example
and the family for every integer $q\ge2$. The unnumbered discussion
in Section~\ref{sec:discussion}, including the sharper estimates in
Section~\ref{sec:sharper}, is outside the formalization.
The archive's \texttt{SCOPE.md} maps statements to declarations.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{9}
\raggedright
\bibitem{HB}
C.~Heegard and T.~Berger.
Rate distortion when side information may be absent.
\emph{IEEE Trans. Inf. Theory} \textbf{31}(6), 727--734 (1985).
\doi{10.1109/TIT.1985.1057103}.

\bibitem{TCG}
R.~Timo, T.~Chan and A.~Grant.
Rate distortion with side-information at many decoders.
\emph{IEEE Trans. Inf. Theory} \textbf{57}(8), 5240--5257 (2011).
\doi{10.1109/TIT.2011.2158472}. \arx{0901.1705}.

\bibitem{TOW}
R.~Timo, T.~J.~Oechtering and M.~Wigger.
Source coding problems with conditionally less noisy side information.
\emph{IEEE Trans. Inf. Theory} \textbf{60}(9), 5516--5532 (2014).
\doi{10.1109/TIT.2014.2337297}.

\bibitem{Wat}
S.~Watanabe.
The rate-distortion function for product of two sources with side-information
at decoders.
\emph{IEEE Trans. Inf. Theory} \textbf{59}(9), 5678--5691 (2013).
\doi{10.1109/TIT.2013.2266654}.

\bibitem{SJ}
H.~Sun and S.~A.~Jafar.
On the capacity of computation broadcast.
\emph{IEEE Trans. Inf. Theory} \textbf{66}(6), 3417--3434 (2020).
\doi{10.1109/TIT.2019.2959760}.

\bibitem{MKS}
D.~Malak, V.~Kumar K.~P.\ and M.~R.~Deylam Salehi.
Graph-theoretic bounds for non-linear function computation broadcast.
\arx{2610.08202} (2026).

\bibitem{Amb}
A.~Ambainis. Optimal bounds on the classical value of the repeated CHSH game.
\arx{2608.16439} (2026).

\bibitem{Mer}
G.~Mergen.
\href{https://www.gokhanmergen.com/agentic-information-theory/papers/gray-wyner-lossy-dual-certificates.html}{Lossy Gray--Wyner coding with side information: nested-envelope duality and cut-set separation}.
Preprint, Agentic Information Theory (2026).
\end{thebibliography}
\end{document}